\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,textwidth=152mm,textheight=239mm,centering,footskip=10mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Real zeros of zero-dimensional Abelian integrals on one pair of inverse branches},
 pdfauthor={Kevin Cui},pdfsubject={Real zeros on a fixed simple zero-cycle}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\za}{Z_{\mathrm{adj}}}
\newcommand{\zp}{Z_{\mathrm{pair}}}
\newcommand{\dd}{\mathrm d}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\eps}{\varepsilon}
\title{\vspace{-2.5em}\LARGE Real zeros of zero-dimensional Abelian integrals\\[3pt]
on one pair of inverse branches}
\author{Kevin Cui}
\date{}
\begin{document}
\maketitle
\vspace{-1.8em}
\begin{abstract}
Let \(x_-<x_+\) be two adjacent real inverse branches of a polynomial
\(f\) between consecutive real critical values. For each integer \(d\ge1\)
we construct rational polynomials \(f,g\) of degrees \(50d+3,50d+2\)
for which \(g(x_+)-g(x_-)\) has at least \(105d\) distinct simple zeros
on that one bounded interval. The branches meet at its lower endpoint.
The construction extends to every larger pair of consecutive degrees,
giving a lower limit of at least \(21/10\) for the maximal count divided
by \(\deg f\). This disproves the real asymptotic prediction of Gavrilov
and Movasati. The proof matches the values of two polynomial primitives
at moving pairs of points. A first-order cancellation leaves a
third-order equation for the second primitive. We also give an explicit rational example
of degrees \(19,18\) with at least \(35\) simple zeros. For degrees \(4,3\)
the exact maximum is three on a fixed pair and two if adjacency is required.
\end{abstract}

\section{One real interval and one cycle}\label{sec:intro}

Let \(f,g\in\R[x]\) with \(\deg f\ge2\), and put
\[
 \Sigma_f=\{f(z):z\in\C,\ f'(z)=0\}.
\]
We take a bounded open interval \(J=(a,b)\) whose endpoints are
consecutive elements of \(\Sigma_f\cap\R\). In particular, a real value
of a nonreal critical point cannot lie in \(J\).
Choose two real analytic functions \(x_-<x_+\) on \(J\) with
\(f(x_\pm(t))=t\). The formal difference \(C(t)=x_+(t)-x_-(t)\) is
a simple zero-cycle. Its Abelian integral is
\begin{equation}\label{eq:I}
 I(t)=\int_{C(t)}g=g(x_+(t))-g(x_-(t)).
\end{equation}
The pair is \emph{adjacent} if no real root of \(f(x)=t\) lies strictly
between these two roots for any \(t\in J\). Adjacency of critical
values and adjacency of roots are separate requirements.

For integers \(m\ge3\), \(n\ge1\), write \(\zp(m,n)\) for the supremum
of the number of distinct isolated zeros of \eqref{eq:I}, over all such
choices with \(\deg f=m,\ \deg g=n\). Write \(\za(m,n)\) for the
supremum with the additional adjacency requirement. Throughout, the pair
is fixed on all of \(J\). A simple zero means \(I'(t)\ne0\) at a zero.
We call \(f\) Morse if its complex critical points are simple and their
critical values pairwise distinct.

\begin{theorem}\label{thm:main}
For every integer \(d\ge1\) and every integer \(m\ge50d+3\), there
are \(f,g\in\Q[x]\) of exact degrees \(m,m-1\), respectively, with \(f\)
Morse, and an interval \(J\) and an adjacent pair as above, such that
the branches meet at the lower endpoint and \(I\) has at least \(105d\)
distinct simple zeros in \(J\). In particular,
\begin{equation}\label{eq:lim}
 \za(m,m-1)\ge105\left\lfloor\frac{m-3}{50}\right\rfloor
 \quad(m\ge53),\qquad
 \liminf_{m\to\infty}\frac{\za(m,m-1)}{m}\ge\frac{21}{10}.
\end{equation}
For every \(m\ge19\), the same geometric and simplicity conditions
can also be achieved with at least
\begin{equation}\label{eq:smaller}
 m-2+18\left\lfloor\frac{m-2}{17}\right\rfloor
\end{equation}
zeros. Each bound holds for the displacement of the chosen cycle for
all sufficiently small nonzero real perturbation parameters.
\end{theorem}

Both lower bounds apply also under degree ceilings. Section~\ref{sec:explicit}
gives rational formulas for \(m=19\). Section~\ref{sec:quartic} proves
\(\zp(4,3)=3\) and \(\za(4,3)=2\).

\subsection{Relation to the real zero problem}

Gavrilov and Movasati \cite[Theorem~1 and \S4]{GM} considered a continuous
family of simple cycles on a simply connected complex domain avoiding
\(\Sigma_f\). For real coefficients they count real heights in this
domain, with degree bounds \(m,n\), and denote the extremal number by
\(Z(m,n,\R,0)\). Their B\'ezout bound is \((m-1)(n-1)/2\).
The introduction of \cite[p.~243]{GM} suggests that
\(Z(m,m-1,\R,0)/m\) tends to one. A compact subinterval of \(J\)
containing the selected zeros has a simply connected complex neighborhood
disjoint from \(\Sigma_f\). The same pair extends there by analytic
continuation. Thus \eqref{eq:lim} gives a lower limit of at least
\(21/10\) in their setting as well. The paper also reports numerical
evidence due to D.~Novikov against the strict Chebyshev property
\cite[p.~244, footnote~1]{GM}. The distinction between counting
intersections and concentrating zeros in one interval is discussed
by Uribe and Movasati \cite[\S3.5]{MU}.

For a fixed \(f,C\), let \(\mathcal V_n\) be the real vector space of
\eqref{eq:I} as \(g\) varies through polynomials of degree at most \(n\).
Its dimension is at most \(n\), since constants give zero. When \(f\)
is Morse and \(n=m-1\), equality holds. Indeed, the covering obtained
by removing the critical values and their preimages is connected. Its
monodromy is transitive and generated by the transpositions around the
finite critical values. The graph of these transpositions is connected,
so they generate the full symmetric group. If one pair has identically
equal \(g\)-values, continuation gives equal values on a full regular
fiber. Subtracting that common value gives a polynomial of degree at
most \(m-1\) with \(m\) roots. Hence \(g\) is constant.
A Chebyshev bound with accuracy \(c\) allows at most
\(\dim\mathcal V_n-1+c\) zeros of a nonzero member.
At \(m=50d+3\), \(n=m-1\), the examples force \(c\ge55d-1\).

Bravo, Marde\v{s}i\'c, Novikov and Pontigo-Herrera \cite{BMNP}
count a height if a branch of the multivalued function vanishes there.
Their Theorem~D concerns this complex count. Problem~8.5 asks for
bounds and a Chebyshev property with real data between adjacent critical
values. Here and below their numbering refers to the preprint
\cite[pp.~3--4, 8, 27]{BMNP}. Our examples disprove the Chebyshev
bound for the first Melnikov function \(M_1=-I\) even on a single pair.
They also give lower bounds for the actual displacement, whose
dependence on \(g\) is nonlinear. We do not determine the general
optimal real bound or the growth rate beyond the lower limits proved
here. The problem concerns zero-cycles and gives no count of planar
limit cycles.

\subsection{Persistence under deformation}\label{sec:motion}

Set \(f_\eps=f+\eps g\). With \(x_\pm(t,\eps)\) the continued branches
of \(f_\eps\), the displacement in \cite[(1.5)--(1.7)]{BMNP} is
\[
 \Delta(t,\eps)=f(x_+(t,\eps))-f(x_-(t,\eps))
 =-\eps\{g(x_+(t,\eps))-g(x_-(t,\eps))\}.
\]
Suppose \(f\) is Morse and \(\deg g<\deg f\). Select finitely many simple
zeros of \(I\) in the interior of a compact interval \(K\subset J\).
They persist as distinct simple zeros of \(\Delta\) in \(K\) for every real
\(0<|\eps|<\eps_0\), for some \(\eps_0>0\). Indeed the degree stays fixed,
the critical values stay distinct and nonreal ones stay off the real axis.
Thus \(K\) remains between the continued endpoints. The real inverse
branches continue over \(K\) and extend to the full interval between
these endpoints, preserving their order and any adjacency.

For a selected zero \(t_*\), put \(u_\pm=x_\pm(t_*)\).
Both points remain on the continued pair at the exact new height
\(t_*+\eps g(u_+)\), since \(g(u_+)=g(u_-)\).
The numerator of the derivative of the difference of the two
\(g\)-values there is
\[
 g'(u_+)f_\eps'(u_-)-g'(u_-)f_\eps'(u_+)
 =g'(u_+)f'(u_-)-g'(u_-)f'(u_+)\ne0 .
\]
The denominator remains nonzero. A common small choice of \(\eps_0\)
keeps all the new heights distinct. At \(\eps=0\) the displacement
vanishes identically.

\subsection{Strategy}

One local model gives \(35\) changes of sign using two polynomials
of degree nine as local height functions. We insert copies at
different heights on a single pair of monotone arcs. Each copy uses
eight lower derivatives on each arc. The remaining cost comes from
matching two values across each pair of points. We first separate the
local interpolation from this matching problem. Fixed nodes after a
prescribed translation give \eqref{eq:smaller}. Letting the translations
themselves vary gives a triangular system at third order, and reduces
the degree cost of three copies from \(51\) to \(50\).

\section{From matched values to real zeros}\label{sec:local}

\begin{definition}\label{def:model}
A model of odd degree \(D\ge3\) with \(r\ge1\) sign changes consists
of real polynomials \(P,Q,U,V\) and real numbers \(w_0<\cdots<w_r\).
The polynomials \(P,Q\) are monic of degree \(D\), with \(P',Q'>0\)
on \(\R\). We require
\[
 \deg U,\deg V\le D,\qquad [x^D]U=1,\qquad [x^D]V=-1.
\]
With \(P^{-1},Q^{-1}\) the real inverses, let
\[
 H(w)=U(P^{-1}(w))-V(Q^{-1}(w)).
\]
We require \(H(w_{j-1})H(w_j)<0\) for \(1\le j\le r\).
\end{definition}

The degree restriction is essential. If only the coefficients at
degree \(D\) were fixed, take \(P=Q=x+x^D\), \(V=-x^D\) and
\(U=x^D+x^{D+1}L(x)\). At any finite list of distinct positive
arguments \(u_j\), interpolation of \(L\) makes
\(H(P(u_j))=2u_j^D+u_j^{D+1}L(u_j)\) alternate arbitrarily often.
No bound on the global degrees independent of that list could then
suffice, by the B\'ezout bound.

Fix \(k\ge1\) pairs indexed by \(i=1,\dots,k\). At each pair choose
a model of degree \(D_i=e_i+1\), or let \(e_i=0\) and call the pair
ordinary. Write \(r_i=1\) for an ordinary pair. In particular, all
\(e_i\) are nonnegative even integers. Put \(M=2\sum_i e_i\).

\begin{lemma}[Matching criterion]\label{lem:match}
Let \(\theta\) vary near \(\theta_0\) in \(\R^{2k}\). Suppose that
real nodes \(b_i^\pm\), and polynomials \(A,B\) of degrees at most
\(m_0,m_0-1\), depend real analytically on \(\theta\), where
\(m_0\ge M+2\). Suppose throughout the family that
\begin{equation}\label{eq:base}
 A'=D_*W,\qquad B'=D_*Y,\qquad
 D_*(x)=\prod_{i=1}^k\big((x-b_i^-)(x-b_i^+)\big)^{e_i},
\end{equation}
with polynomial weights. At \(\theta_0\) assume the following.
\begin{enumerate}
\item \(A\) has degree \(m_0\). All real roots of \(W\) are simple.
They consist of a central root \(\xi\), a right root
\(\rho\), and possibly a left root \(\lambda\). If the left root
is absent put \(\lambda=-\infty\). We have
\[
 \lambda<b_k^-<\cdots<b_1^-<\xi<b_1^+<\cdots<b_k^+<\rho ,
\]
and \(W<0\) on \((\lambda,\xi)\), \(W>0\) on \((\xi,\rho)\).
\item The map
\begin{equation}\label{eq:match}
 \theta\longmapsto
 \big(A(b_i^+)-A(b_i^-),\,B(b_i^+)-B(b_i^-)\big)_{i=1}^k
\end{equation}
vanishes and has invertible derivative.
\item For every \(i\), the two numbers
\(\gamma_i^\pm=(Y/W)(b_i^\pm)\) are distinct.
\end{enumerate}
Then for each integer \(m\ge m_0\) there are rational polynomials
of degrees \(m,m-1\) with all the geometric properties in
Theorem~\ref{thm:main} and at least \(\sum_i r_i\) distinct simple
zeros on the chosen pair.
\end{lemma}

\begin{proof}
The two inner arcs of \(A\) are strictly increasing outwards, since
\(D_*\ge0\) and its zeros are isolated. Their common node heights
are strictly increasing with \(i\), above the central minimum and
below both outer maxima, with \(A(-\infty)=+\infty\) if needed.

\smallskip\noindent
\emph{Local coordinates.}
For \(e_i>0\), write \(x=b_i^\pm\pm\sigma_i^\pm v\), choosing
\(\sigma_i^\pm>0\) so that at \(\theta_0\) the first nonconstant
term of \(A\) is \(v^{D_i}\). This is possible by the signs of \(W\)
and the exact order \(e_i\) of the zero of \(A'\). The coefficient
of \(v^{D_i}\) for \(B\) is then \(\gamma_i^\pm\). Freeze the scales,
and set
\[
 h_i=(\gamma_i^++\gamma_i^-)/2,\quad
 \ell_i=(\gamma_i^+-\gamma_i^-)/2\ne0.
\]
The prescribed pairs of local polynomials for \(A,B\), respectively,
are
\begin{align*}
 (P_i^+,P_i^-)&=(P_i,Q_i),\\
 (S_i^+,S_i^-)&=(h_iP_i+\ell_i U_i,\ h_iQ_i+\ell_i V_i).
\end{align*}
Their degree-\(D_i\) coefficients agree with the ones just found.
At a common height \(w\) the difference of the two second polynomials
evaluated on the respective inverses is \(\ell_i H_i(w)\).

\smallskip\noindent
\emph{Interpolation with moving nodes.}
For a small parameter \(\delta\), add a correction of degree at most
\(M\) to each primitive, normalized to vanish at \(x=0\).
At each current node \(b_i^\pm(\theta)\) with \(e_i>0\), in the
coordinates just chosen, prescribe the coefficients of \(v^j\),
\(1\le j\le e_i\), of these corrections to be
\[
 \delta^{D_i-j}[v^j]P_i^\pm,\qquad
 \delta^{D_i-j}[v^j]S_i^\pm.
\]
The uncorrected primitives have all these coefficients zero by
\eqref{eq:base}. There are \(M\) conditions per correction. In the
homogeneous problem its derivative is divisible by \(D_*\) and has
degree \(<M\), hence is zero. The square systems are invertible, also
when the nodes vary slightly. Their solutions are analytic in
\((\theta,\delta)\) and identically zero for \(\delta=0\).
For \(M=0\) take zero corrections.

Denote the corrected primitives by \(A_\delta,B_\delta\).
For each model pair impose
\begin{align*}
 A_\delta(b_i^+)-A_\delta(b_i^-)
   &=\delta^{D_i}\big(P_i^+(0)-P_i^-(0)\big),\\
 B_\delta(b_i^+)-B_\delta(b_i^-)
   &=\delta^{D_i}\big(S_i^+(0)-S_i^-(0)\big).
\end{align*}
Set both right sides to zero for ordinary pairs. At \(\delta=0\)
these are precisely \eqref{eq:match}, including their derivatives in
\(\theta\). The implicit function theorem supplies \(\theta(\delta)\)
with \(\theta(0)=\theta_0\) satisfying all these equations.

\smallskip\noindent
\emph{Common heights and critical points.}
For each model pair define
\(a_i(\delta)=A_\delta(b_i^\pm)-\delta^{D_i}P_i^\pm(0)\)
and \(b_i(\delta)=B_\delta(b_i^\pm)-\delta^{D_i}S_i^\pm(0)\).
Each quantity is independent of the sign. At
\(x=b_i^\pm\pm\sigma_i^\pm\delta u\) we obtain, as \(\delta\downarrow0\),
\begin{equation}\label{eq:zoom}
 \left(\frac{A_\delta(x)-a_i(\delta)}{\delta^{D_i}},
       \frac{B_\delta(x)-b_i(\delta)}{\delta^{D_i}}\right)
 \longrightarrow \big(P_i^\pm(u),S_i^\pm(u)\big).
\end{equation}
Indeed the lower coefficients are exact, the degree-\(D_i\) ones converge
by continuity and higher ones carry positive powers of \(\delta\).
The common translations must be taken after interpolation, since they
can change by much more than \(\delta^{D_i}\).

The convergence is coefficientwise and holds with derivatives on
bounded complex disks. In the original coordinate a small disk around
each model node contains exactly \(e_i\) roots of \(A_\delta'\), counted
with multiplicity, by continuity of the roots. In the scaled coordinate
take disjoint small disks around the distinct roots of \((P_i^\pm)'\),
avoiding the real axis. By Rouch\'e's theorem applied to the derivatives
in \eqref{eq:zoom}, these account for \(e_i\) nonreal roots, all inside
the original disk for small \(\delta>0\). This exhausts its multiplicity,
including any possible intermediate scale. All other critical points
stay near roots of \(W\), with the real simple ones persisting and
nonreal ones staying off the axis. The degree is unchanged.

Thus the central minimum and outer maxima still delimit the same two
monotone arcs. All the heights
\(a_i(\delta)+\delta^{D_i}w_{i,j}\) lie strictly inside their common
range, in disjoint groups ordered by \(i\). For fixed \(w_{i,j}\)
the two scaled inverse images converge to the inverses of \(P_i^\pm\).
To see this, bracket each limiting inverse by two nearby real arguments
and use strict monotonicity and \eqref{eq:zoom}. The corresponding
integral divided by \(\delta^{D_i}\) tends to
\(\ell_iH_i(w_{i,j})\). This gives \(r_i\) disjoint open intervals
of sign change for that pair of nodes. No sign comparison between
groups is needed. For an ordinary pair we have exact equality at
a common height and the derivative of the integral tends to
\(\gamma_i^+-\gamma_i^-\ne0\). Choose a small sign bracket around
that height disjoint from the other groups.

\smallskip\noindent
\emph{Exact degrees and rational coefficients.}
Fix one sufficiently small \(\delta>0\) and all these bracket endpoints.
If \(m>m_0\), add \(\eta x^m\) to \(A_\delta\) with real
\(\eta\ne0\) arbitrarily small. The bounded critical points persist
with their multiplicities counted locally. Every escaping critical
point \(z\) satisfies, writing \(a_*=[x^{m_0}]A_\delta\),
\[
 \eta z^{m-m_0}\longrightarrow-\frac{m_0a_*}{m},
 \qquad
 \frac{A_\delta(z)+\eta z^m}{z^{m_0}}
 \longrightarrow (1-m_0/m)a_*\ne0 .
\]
No new critical value enters the bounded range from the central minimum
to the lower finite outer maximum. The arcs over the fixed brackets
persist by continuity on compact sets. If the left arc was unbounded,
its continuation reaches the upper endpoint of this range before
any new outer critical point, by the same continuity. Thus the pair
remains adjacent throughout the range.

At exact degree \(m\) these strict real conditions persist on an open
coefficient neighborhood. The Morse condition is dense there. Indeed,
the discriminants of \(f'\) and of \(\Res_x(f(x)-t,f'(x))\) in \(t\)
exclude a proper algebraic set, as witnessed by \(x^m-mx\).
Choose rational \(f\) in this open Morse subset. A nonreal critical
point with real value would share its value with its conjugate.
The central minimum and the lower finite outer maximum therefore
give consecutive real critical values, with the selected pair meeting
at the minimum. Choose rational \(g\) of degree exactly \(m-1\) as
close to \(B_\delta\) as necessary to preserve all endpoint signs.

\par\smallskip
\begin{samepage}
\noindent\emph{Simplicity.}
On a compact interval inside \(J\) containing the brackets in its
interior, the analytic function
\[
 \phi(t)=\frac{g(x_+(t))-g(x_-(t))}{x_+(t)-x_-(t)}
\]
is nonconstant by the signs. Its derivative has finitely many zeros
there. Replacing \(g\) by \(g+\tau x\) adds \(\tau\) to \(\phi\).
Choose a sufficiently small rational \(\tau\) avoiding the negatives
of those finitely many critical values. All signs persist and every
zero in the brackets is simple.\qedhere
\end{samepage}
\end{proof}

\section{Translation and first-order matching}\label{sec:first}

We construct the families needed in Lemma~\ref{lem:match}. Fix
\(0<a_1<\cdots<a_k\), set \(t_i=a_i^2\), and put
\[
 T(t)=\prod_i(t-t_i),\qquad p(t)=\prod_i(t-t_i)^{e_i},
 \qquad M=2\deg p .
\]
In the matching calculation only, \(t=x^2\) is an auxiliary variable,
independent of the height in \eqref{eq:I}. Translate both nodes of
pair \(i\) by \(s c_i\), where \(s\) is small, and write
\begin{equation}\label{eq:Ds}
 b_i^\pm=\pm a_i+s c_i,\qquad
 D_s(x)=\prod_i\big((x-s c_i)^2-t_i\big)^{e_i}.
\end{equation}
In particular \(D_0=p(x^2)\). Primitives in this and the next section
are normalized to vanish at zero.

\begin{lemma}[First variation]\label{lem:first}
For fixed \(c_i\) and polynomials \(H,E\), let
\(J_s'=D_s(x)(xH(t)+sE(t))\). The expressions
\[
 L_i(s)=\frac{J_s(b_i^+)-J_s(b_i^-)}{2s}
\]
extend to even polynomials of \(s\). They vanish at \(s=0\) for all
\(i\) if and only if there is a polynomial \(A\) such that
\begin{equation}\label{eq:first}
 \begin{split}
 A(t_i)&=-c_i H(t_i),\\
 E(t)&=A(t)+2t A'(t)
      +2t\sum_i e_i\frac{A(t)+c_i H(t)}{t-t_i}.
 \end{split}
\end{equation}
In this case \([s]J_s=x p(t)A(t)\) and
\(\deg A\le\max(\deg H,\deg E)\), with \(\deg0=-\infty\).
\end{lemma}

\begin{proof}
Reflection of \(x,s\) together preserves \(J_s(x)\) and exchanges
the two endpoints up to reflection. For \(J_1=[s]J_s\) we have
\[
 J_1'(x)=p(t)\left(E(t)-2t H(t)\sum_i\frac{e_i c_i}{t-t_i}\right),
 \qquad L_i(0)=J_1(a_i)+c_i a_i p(t_i)H(t_i).
\]
If \(e_i>0\), vanishing of \(L_i(0)\) gives \(J_1(a_i)=0\), and
\(J_1'\) vanishes there to order at least \(e_i-1\). Oddness now
gives \(J_1=xp(t)A(t)\) for a polynomial \(A\). Comparison of degrees
in the derivative gives the bound. Differentiate this expression
and compare the coefficients of \((t-t_i)^{-1}\) after dividing by
\(p\). This gives \(A(t_i)=-c_iH(t_i)\) for \(e_i>0\), while the
same formula follows from the endpoint term for \(e_i=0\).
Rearrangement gives \eqref{eq:first}. Conversely each quotient with
\(e_i>0\) is polynomial and differentiation gives the displayed \(J_1'\),
with the required constant and endpoint values.
\end{proof}

\begin{proposition}[Prescribed translations]\label{prop:first}
For any \(k\ge1\) and any models and ordinary pairs as in
Section~\ref{sec:local}, Lemma~\ref{lem:match} applies with
\(m_0=M+k+2\).
\end{proposition}

\begin{proof}
Let \(q=\lceil k/2\rceil,\ r=\lfloor k/2\rfloor\), and set \(c_i=t_i^q\).
Use the \(k\)-dimensional space of coefficients
\(\deg H<r,\ \deg E<q\), with \(H=0\) if \(r=0\).
The map \((H,E)\mapsto(L_i(0))_i\) is invertible.
In its kernel, Lemma~\ref{lem:first} gives \(\deg A<q\).
Then \(A+t^qH\) has degree at most \(k-1\) and vanishes at all \(t_i\).
Its two groups of powers are disjoint, so \(A=H=0\) and then \(E=0\).
The map stays invertible at small \(s\).

Construct two weights from
\[
 H_1=1,\quad A_1=-t^q,\qquad
 T=A_2+t^q H_2,\quad \deg A_2<q,
\]
where \(H_2\) is monic of degree \(r\). Supply \(E_1,E_2\) by
\eqref{eq:first}. Then \(E_1\) has leading term
\(-(M+2q+1)t^q\) and \(\deg E_2\le r\).
To each \(xH_j+sE_j\) add a correction \(x\Delta H_j+s\Delta E_j\)
from the low-degree space so that all \(L_i(s)=0\) exactly.
The correcting coefficients are \(O(s^2)\) since the uncorrected
residuals are even and vanish at zero. Call the resulting weights
\(V_s,W_s\), of degrees \(2q,2r+1\), respectively.

At \(b_i^\pm\) the uncorrected weight has expansion
\[
 \pm a_i H_j(t_i)+
 s\big\{c_i(H_j(t_i)+2t_i H_j'(t_i))+E_j(t_i)\big\}+O(s^2).
\]
Consequently
\[
 (W_s-H_2(t_i)V_s)(b_i^\pm)
  =2s t_i(1+e_i)T'(t_i)+O(s^2).
\]
Indeed, in subtracting the expressions \eqref{eq:first} the quotients
indexed by any other node cancel at \(t_i\). The quotient indexed by
\(i\) contributes the derivative of its numerator. The common factor
is \(A_2'(t_i)+c_i H_2'(t_i)-H_2(t_i)A_1'(t_i)=T'(t_i)\).
The leading terms of \(V_s(b_i^\pm)\) have opposite signs, while the
displayed first-order terms are equal and nonzero. The two endpoint
vectors of the weights are therefore linearly independent.

On bounded sets \(V_s\to x\) and, for \(s>0,\ \nu=1/(2q-1)\),
\[
 s^\nu V_s(s^{-\nu}z)\longrightarrow z-(M+2q+1)z^{2q}
\]
coefficientwise. The limit has full degree and simple roots, with
just two real ones. Thus \(V_s\) has a simple real root near zero
and a simple positive root tending to infinity, with the required
signs on the inner arcs. Fix \(s>0\) sufficiently small. For odd \(k\)
take the two weights in \eqref{eq:base} to be \(V_s,W_s\) in that order.
For even \(k\) take \(V_s-\eta W_s,V_s\), with \(\eta>0\) sufficiently
small. Now \(W_s\) is monic of degree \(2q+1\). The extra root of the
first weight escapes to negative infinity, since the leading coefficient
of \(V_s\) is negative and the sum of roots of \(V_s-\eta W_s\)
tends to \(-\infty\). All finite roots persist. In each case the change
of weights is invertible, and the primitive degrees are \(M+k+2,M+k+1\).

Finally vary the two weights independently by arbitrary polynomials of
degree at most \(k-1\). For fixed \(s\ne0\) these are precisely the
variations \(x\Delta H+s\Delta E\) used above. The derivative of the
matching map has two invertible blocks by the same calculation of
\(L_i(s)\), with a factor \(2s\) per row. All hypotheses hold.
\end{proof}

\section{Third-order matching with moving nodes}\label{sec:cubic}

\begin{theorem}\label{thm:cubic}
Let \(k=3d\), \(d\ge1\). For any models and ordinary pairs as in
Section~\ref{sec:local}, Lemma~\ref{lem:match} applies with
\(m_0=M+2d+3\).
\end{theorem}

The proof occupies this section. The main point is to solve the
\(2k\) value equations while retaining the freedom to prescribe lower
derivatives. We allow the \(c_i\) in \eqref{eq:Ds} to vary.

\subsection{Eliminating the first set of value equations}

Choose \(C(t)\) monic of degree \(d\) with \(C(0)=0\). In
\eqref{eq:first} use the \emph{reference} shifts \(C(t_i)\) and take
\[
 (H,A)=(1,-C),\qquad (H,A)=(t,-tC).
\]
Denote the resulting polynomials by \(E_F,E_G\).
Their leading terms are \(-(M+2d+1)t^d\) and
\(-(M+2d+3)t^{d+1}\). Also \(E_G-tE_F=-2tC\).
These polynomials depend on \(C\) alone, even when the current
\(c_i\) differ from the reference shifts. Let
\begin{equation}\label{eq:weights}
 \begin{aligned}
 F_s'&=D_s W_F,&\qquad W_F&=x+sE_F(t),\\
 G_s'&=D_s W_G,& W_G&=x^3+sE_G(t)+s^2 xB(t)+s^3 E(t),
 \end{aligned}
\end{equation}
where \(B\in\operatorname{span}\{t^2,\ldots,t^d\}\), taken to be zero
if \(d=1\), and \(\deg E\le d+1\). Besides \(c_1,\dots,c_k\), the free
parameters are the \(d-1\) intermediate coefficients of \(C\), the
\(d-1\) coefficients of \(B\), and the \(d+2\) coefficients of \(E\).

For \(F_s\), divide the differences by \(2s\). At \(s=0\) the choice
\(c_i=C(t_i)\) solves the resulting equations. Their derivative in
the \(c_i\) is invertible. Indeed, in a kernel direction \(\dot c_i\)
the linearized equations are precisely those of Lemma~\ref{lem:first}
with shifts \(\dot c_i\), \(H=1\) and \(E=0\), since \(E_F\) is held
fixed. Thus \(A\) is constant, \(\dot c_i=-A\), and substitution in
\eqref{eq:first} gives \(A=0\). The analytic implicit function theorem
now gives, locally at each \(C\),
\[
 c_i=c_i(s,C)=C(t_i)+O(s^2),
\]
even in \(s\) by uniqueness. All paired \(F_s\)-values coincide exactly.
The first variations of the paired \(G_s\)-differences also vanish.

\subsection{A polynomial encoding all third variations}

Let \(C_s\) be the interpolant of degree \(<k\) at \(t_i\) with
values \(c_i(s,C)\), so \(C_s=C+O(s^2)\). For \(J=F,G\) set
\[
 U_J(x,s)=\frac{J_s(x+sC_s(t))-J_s(-x+sC_s(t))}{2}.
\]
It is odd in \(x\) and odd analytic in \(s\) with \(C,B,E\) fixed.
Write \(J_j=[s^j]J_s\) after eliminating the shifts. Since
\[
 F_0'=xp,\qquad G_0'=t F_0',\qquad
 F_1=-xpC,\qquad G_1=tF_1 ,
\]
the coefficients of \(s\) in both \(U_J\) vanish identically in \(x\).
Define the odd polynomial
\begin{equation}\label{eq:K}
 K(x)=[s^3](U_G-tU_F).
\end{equation}

For every small \(s\), the \(x\)-derivatives of both \(U_J\) are
divisible by \(p(x^2)\). At \(x=\pm a_i\) each composed argument lands
on one of the two nodes, where \(J_s'\) has a factor of order \(e_i\).
Moreover \(U_F(a_i,s)=0\), so \(U_F\) vanishes to order at least
\(e_i+1\) at both signed nodes. It follows that \(p(x^2)\mid K'(x)\).
Divide \(K(x)/x\), a polynomial in \(t\), by \(p(t)\) to obtain
\begin{equation}\label{eq:division}
 K=xp(t)R(t)+xR_0(t),\quad \deg R_0<\deg p .
\end{equation}
For \(p=1\) the remainder is zero. We have the equivalence
\begin{equation}\label{eq:equiv}
 K(a_i)=0\ \ (1\le i\le k)
 \quad\Longleftrightarrow\quad T\mid R .
\end{equation}
In the forward direction the derivative divisibility gives order at
least \(e_i+1\) at each signed node. Hence \(xpT\mid K\).
Conversely \(T\mid R\) makes \((xpR)'\) divisible by \(p\). The
derivative of the remainder term has degree \(<M\), so it is zero,
and the odd remainder term vanishes. This argument applies unchanged
to parameter derivatives of \(K,R\), since \(p,T\) are fixed.

\subsection{Computing the quotient}

Write \([\,\cdot\,]_+\) for the polynomial part at infinity in \(t\), and
\[
 L=\frac{p'}p=\sum_i\frac{e_i}{t-t_i},\qquad
 L_c=\sum_i\frac{e_i C(t_i)}{t-t_i}.
\]
Derivatives of functions of \(t\) are in \(t\), while those of
\(F_j,G_j\) are in \(x\). Taylor expansion of \eqref{eq:K} gives
\begin{align}
 K={}&G_3-tF_3+C(G_2'-tF_2')\notag\\
     &+\tfrac12 C^2(G_1''-tF_1'')+
          \tfrac16 C^3(G_0'''-tF_0''').\label{eq:expand}
\end{align}
Indeed, only odd powers in \(x\) survive the half-difference, and
the additional translation term \([s^2]C_s\) multiplies
\(G_0'-tF_0'=0\). The coefficients \(F_3,G_3\) themselves still
include the variation of \(D_s\).
Since \([s]D_s=-2xpL_c\), the combination \(G_2'-tF_2'\)
in \eqref{eq:expand} follows from
\(W_G-tW_F=-2stC+s^2xB+s^3E\). The remaining two differences follow
by differentiating \(G_1=tF_1\) and \(G_0'=tF_0'\). Explicitly,
\begin{align*}
 (G_2'-tF_2')/(xp)&=B+4tCL_c,\\
 (G_1''-tF_1'')/(xp)&=-6C-8tLC-8tC',\\
 (G_0'''-tF_0''')/(xp)&=6+8tL .
\end{align*}
Dividing by \(xp\) in \eqref{eq:expand} and collecting terms yields
\begin{equation}\label{eq:R}
 R=\left[
 \frac{G_3-tF_3}{xp}+CB+4tC^2L_c-2C^3
 -\frac83 tLC^3-\frac43 t(C^3)'
 \right]_+ .
\end{equation}
The first fraction is rational in \(t\) by parity. Its polynomial part
has degree at most \(d+1\), because the primitive degrees are at most
\(M+2d+1,M+2d+3\), respectively. The next two terms contribute
degrees at most \(2d\). Thus \(R\) has degree \(3d=k\) with fixed
leading coefficient
\[
 \alpha=-2-4d-\frac83\sum_i e_i\ne0.
\]

\subsection{The triangular system and its rank}

By \eqref{eq:equiv} our equations are \(R=\alpha T\).
We match the remaining coefficients in descending order.

\smallskip\noindent
\emph{Powers \(2d<j<3d\).}
Since \(tL=\sum_i e_i+O(t^{-1})\), the coefficient at degree \(j\)
is
\[
 \left(-2-\frac43j-\frac83\sum_i e_i\right)[t^j]C^3
 +\text{a linear combination of higher coefficients of } C^3.
\]
The coefficient \([t^j]C^3\) equals \(3[t^{j-2d}]C\) plus a polynomial
in higher coefficients of the monic \(C\). This uniquely determines
its \(d-1\) free coefficients, with nonzero diagonal entries.

\smallskip\noindent
\emph{Powers \(d+1<j\le2d\).}
The only remaining freedom here occurs in \(CB\), with coefficient
one on \([t^{j-d}]B\). These \(d-1\) equations determine \(B\).
For \(d=1\) both of the first two blocks are empty.

\smallskip\noindent
\emph{Powers \(0\le j\le d+1\).}
The polynomial \(E\) does not affect \(F_s\) or the shifts. Its
contribution to \(G_3\) is
\(\int_0^x p(v^2)E(v^2)\,\dd v\). For \(E=t^j\), division by \(xp\)
gives a polynomial part with leading term
\(t^j/(M+2j+1)\). These last \(d+2\) equations determine \(E\).

The \(k\)-by-\(k\) Jacobian of the coefficients below the leading one
is invertible. The same conclusion holds for the Jacobian of the values \(K(a_i)\). Indeed, if a variation
annihilates all these values, \eqref{eq:equiv} gives \(T\mid\dot R\),
and \(\deg\dot R<k\) forces \(\dot R=0\). At the solution we have
\begin{equation}\label{eq:Ksol}
 K=\alpha xpT .
\end{equation}

Keeping the first set of value equations solved, divide
\(U_G(a_i,s)\) by \(s^3\). These functions extend analytically to
\(s=0\) with values \(K(a_i)\), since \(U_F(a_i,s)=0\) identically.
A second application of the implicit function theorem now gives
\(C,B,E\) analytic in \(s\) making both sets of differences vanish
exactly. For each sufficiently small fixed \(s\ne0\) the full matching
map has invertible derivative in \((c_i,C,B,E)\), where the polynomial
variables denote their free coefficients. In fact, the first diagonal
block in the \(c_i\) is invertible after removing \(2s\). Eliminating
it gives the derivative of the reduced system just solved, multiplied
by \(2s^3\). Both factors are nonzero.

\subsection{Separation of endpoint ratios}\label{sec:ratio}

For the moment set \(\beta_i^\pm=(W_G/W_F)(b_i^\pm)\).
Both tend to \(t_i\), and the denominators tend to \(\pm a_i\).
Use \(F_\pm(x)=F_s(\pm x+sC_s(x^2))\), and similarly \(G_\pm\).
Define, after cancelling polynomial factors,
\[
 B_\pm^*=\left.\frac{F_\pm'(x)}{p(x^2)}\right|_{x=a_i}.
\]
Both tend to \(a_i\). Their difference is \(O(s^3)\), since
\(2U_F=F_+-F_-\) has identically zero linear term for every
choice of the parameters after eliminating the shifts. Division by
a fixed monic factor commutes with coefficientwise expansion.

Along the solved family we have
\(U_G-tU_F=s^3\alpha xpT+o(s^3)\) coefficientwise by
\eqref{eq:Ksol}. Varying \(C,B,E\) does not change this leading
coefficient, since the lower coefficients vanish identically before
the second implicit step. Differentiate in \(x\), divide by \(p\),
and evaluate at \(a_i\). We use \(U_F/p=0\) there, and the chain rule
gives \(G_\pm'/p=B_\pm^*\beta_i^\pm\) at the node. Hence
\begin{align}
 \tfrac12\{B_+^*(\beta_i^+-t_i)-B_-^*(\beta_i^--t_i)\}
 &= s^3\alpha\left.\frac{(xpT)'}p\right|_{x=a_i}+o(s^3)\notag\\
 &=2s^3\alpha t_i(e_i+1)T'(t_i)+o(s^3).
 \label{eq:slope}
\end{align}
In the last equality the terms \(TL\) and \(T'\) at \(t_i\) contribute
\(e_iT'(t_i)\) and \(T'(t_i)\). Replacing \(B_-^*\) by \(B_+^*\)
costs \(o(s^3)\), since \(\beta_i^--t_i=o(1)\).
Thus \(\beta_i^+\ne\beta_i^-\) for every pair when \(s>0\) is small.

\subsection{The first primitive and its real critical points}

To obtain the claimed degrees use the invertible change of primitives
\begin{equation}\label{eq:swap}
 A=G_s+F_s,\qquad B_{\rm new}=F_s.
\end{equation}
This preserves the matching equations and their rank. The new ratios
are \(1/(1+\beta_i^\pm)\), still distinct since \(t_i>0\).
The weight for \(A\) is
\[
 W=x^3+x+s(E_G+E_F)(x^2)+s^2xB(x^2)+s^3E(x^2).
\]
For small positive \(s\), its degree is \(2d+2\) with leading
coefficient \(-s(M+2d+3)+O(s^3)\). On bounded disks it tends to
\(x^3+x\), with three simple roots \(0,\pm\mathrm i\).
For \(\nu=1/(2d-1)\), on the other scale we have
\[
 s^{3\nu} W(s^{-\nu}z)\longrightarrow
 z^3-(M+2d+3)z^{2d+2}.
\]
Indeed the highest power in the \(s^2\)-term has degree \(2d+1\),
and its scaled coefficient is \(O(s^{2-(2d-2)\nu})=o(1)\).
The three bounded roots account for the entire triple root at zero
on this scale. All remaining roots of the limit are simple, and just
one is real, positive. Thus \(W\) has precisely two real roots, one
near zero and one far to the right, both simple. Its signs at the
nodes tend to the signs of \(\pm a_i(1+t_i)\). Since \(D_s\ge0\),
the required geometry follows. Fix such an \(s\), and use all \(2k\)
parameters in \eqref{eq:weights} as independent variables near the
solution. The degrees in \eqref{eq:swap} are \(M+2d+3,M+2d+1\).
Lemma~\ref{lem:match} applies, including the increase of the second
degree. This proves Theorem~\ref{thm:cubic}.

\begin{remark}\label{rem:finite}
For a small exact check take \(d=1,\ e_i=8,\ a_i=i\).
Then \(M=48,\ C=t,\ B=0,\ \alpha=-70\). The solution at third
order has
\[
 E=2520-65170t+\tfrac{132076}{3}t^2,\qquad
 ([s^2]c_i)_{i=1}^3=(-8999/3,-4208/3,36579).
\]
In the product \(W_F(b_i^-)W_G(b_i^+)-W_F(b_i^+)W_G(b_i^-)\),
the coefficients at order three are \(60480,-302400,2721600\).
They agree with \(-4\alpha a_i^3(e_i+1)T'(t_i)\) from
\eqref{eq:slope}. These numbers check the leading terms only.
The analytic continuation to nonzero \(s\) uses the rank argument.
\end{remark}

\section{A degree-nine model}\label{sec:nine}

Set \(N=10^{28}\), \(P(x)=\sum_{j=0}^9 a_jx^j/a_9\) and
\(U(x)=\sum_{j=0}^9 b_jx^j/b_9\), using the integers below. Define
\(Q(x)=-P(-x)\) and \(V(x)=U(-x)\).
\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
\(j\)&\(a_j\)&\(b_j\)\\
\midrule
0&0&0\\
1&\(N\)&\(-283301143\)\\
2&\(-N\)&\(N\)\\
3&\(17337430728429833665508097228\)&\(-19999999999999999757485141994\)\\
4&\(-45082766593620304490805850825\)&\(36312985477350596355222438659\)\\
5&\(56739823985377881196754337922\)&\(-91392890726064082276692342111\)\\
6&\(-22356439817048283992645931828\)&\(151677426001917682770336609100\)\\
7&\(6352984335180723797615629047\)&\(-113115527465110126106273465613\)\\
8&\(-8757811461048623191026982860\)&\(23632959135180256766041811003\)\\
9&\(6520398919100006859265469219\)&\(11018838078468931370848276966\)\\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}\label{prop:nine}
These four polynomials give a model of degree nine with \(35\) sign
changes. The \(36\) ordered sample heights are the numbers
\(w(h)=hN/(1000a_9)\) for both signs of the \(18\) positive integers
\(h\) listed in Table~\ref{tab:bounds}.
\end{proposition}

\begin{proof}
The leading coefficients have the required signs and magnitudes.
Let \(D(x)=a_9P'(x)-N(1+x^8)/10\). Consider the three polynomials
\[
 D(-u),\qquad (1+u)^8D\big(u/(1+u)\big),\qquad D(1+u).
\]
Their smallest coefficients are \(9N/10,\ 9N/10\) and
\(42333695765184127849679750446\), respectively.
For the middle expression the coefficient at \(u^j\) is
\(\sum_{i\le j}\binom{8-i}{j-i}[x^i]D(x)\). Taking \(u\ge0\) in
these three expressions proves \(D(x)>0\) on \(\R\). Thus both \(P'\)
and \(Q'\) are positive.

We give the exact interval calculation for the signs in a form that
will also apply to the explicit example. For two pairs of polynomials
\((A_+,B_+),(A_-,B_-)\) use here \((P,U),(Q,V)\). For each
\(w=w(h)\) and each sign, \(A_\pm(-4)<w<A_\pm(4)\) by substitution.
Take \(L=2^{192}\) and initialize \(l=-4L,\ r=4L\). While \(r-l>1\)
put \(z=\lfloor(l+r)/2\rfloor\). Replace \(l\) by \(z\) if
\(A_\pm(z/L)\le w\), and otherwise replace \(r\) by \(z\).
Then \([l/L,r/L]\) encloses the inverse. For \(B_\pm=\sum b_j^*x^j\)
initialize \([u,v]=[0,0]\). For \(j\) descending from the degree
to zero apply
\begin{equation}\label{eq:horner}
 S=\{ul,ur,vl,vr\},\qquad
 [u,v]\ \longleftarrow\
 [b_j^*+\min S/L,\ b_j^*+\max S/L].
\end{equation}
This is rational interval multiplication and addition, so induction
encloses the desired value. Subtract the intervals in the order
\([u_+-v_-,v_+-u_-]\), denoting the result by \(\mathcal I(h)\).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrcrr@{\qquad}rrcrr@{}}
\toprule
\(j\)&\(h_j\)&sign&\(L_9\)&\(L_{19}\)&
\(j\)&\(h_j\)&sign&\(L_9\)&\(L_{19}\)\\
\midrule
1&44&\(-\)&3287843&1640710&10&189&\(+\)&673&336\\
2&76&\(+\)&195753&97685&11&198&\(-\)&1190&594\\
3&98&\(-\)&27533&13740&12&207&\(+\)&2968&1481\\
4&116&\(+\)&6271&3129&13&215&\(-\)&10011&4996\\
5&132&\(-\)&2017&1006&14&222&\(+\)&43266&21590\\
6&145&\(+\)&968&483&15&230&\(-\)&490368&244705\\
7&158&\(-\)&578&288&16&570&\(+\)&\(10^{22}\)&\(10^{21}\)\\
8&169&\(+\)&474&236&17&10000&\(-\)&\(10^{28}\)&\(10^{27}\)\\
9&179&\(-\)&493&246&18&5000000&\(+\)&\(10^{31}\)&\(10^{31}\)\\
\bottomrule
\end{tabular}
\caption{Signs at \(h_j>0\) and lower bounds for both signs of
\(h_j\), in units of \(10^{-28}\). At \(-h_j\) the signs reverse.
The last three bounds in each column are rounded down to powers of ten.}
\label{tab:bounds}
\end{table}

Multiplying the interval from \eqref{eq:horner} by the indicated sign
gives the bounds in the column \(L_9\), namely
\begin{equation}\label{eq:bounds}
 N\min\big(\sigma(-1)^j\mathcal I(\sigma h_j)\big)\ge L_9(j)
 \qquad(1\le j\le18,\ \sigma=\pm1).
\end{equation}
Here \(\min\) means the lower endpoint. This gives \(36\) strict
alternating signs including the middle change, as also follows from
the oddness of \(H\) and the positive samples. Simplicity of the
local zeros is not needed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use \(k=3d\) copies of Proposition~\ref{prop:nine}. Then \(M=48d\)
and Theorem~\ref{thm:cubic} gives \(m_0=50d+3\) with \(105d\) simple
zeros for each \(m\ge m_0\). In particular for each \(m\ge53\) choose
\(d=\lfloor(m-3)/50\rfloor\). Dividing by \(m\) and using
\(d>(m-3)/50-1\) proves \eqref{eq:lim} along all integers.

For \(m\ge19\) let \(q=\lfloor(m-2)/17\rfloor\) and
\(h=m-2-17q\). Use \(q\) model pairs and \(h\) ordinary pairs.
Proposition~\ref{prop:first} gives \(m_0=16q+(q+h)+2=m\)
and \(35q+h=m-2+18q\) simple zeros. The displacement assertion follows
from Section~\ref{sec:motion}.
\end{proof}

\section{A rational pair of degrees 19 and 18}\label{sec:explicit}

\begin{proposition}\label{prop:19}
The polynomials specified below have degrees \(19,18\), respectively,
and give at least \(35\) distinct simple zeros on a single adjacent
pair between the only two real critical values of \(f\).
\end{proposition}

Put \(\delta=10^{-42}\), \(s_0=512\delta^9\), and
\[
 g_0(x)=(x^2-1)^9,\qquad f_0(x)=\tfrac12(513-511x)g_0(x).
\]
Use the two affine charts
\(X_+(u)=1+\delta u,\ X_-(u)=-1-\delta u/2\). Set \(P_+=P,\ P_-=Q,\ U_+=U,\ U_-=V\) from
Section~\ref{sec:nine}. Define \(f,g\) by adding to \(f_0,g_0\)
the unique corrections of degree at most \(17\) for which
\begin{equation}\label{eq:hermite}
 \frac{f(X_\pm(u))}{s_0}\equiv P_\pm(u),\qquad
 \frac{g(X_\pm(u))}{s_0}\equiv
 \frac{513P_\pm(u)+511U_\pm(u)}{1024}
 \pmod{u^9}.
\end{equation}
Uniqueness follows because a homogeneous correction is divisible by
\((x^2-1)^9\). For an explicit formula, for either polynomial and each
\(c=\pm1\) let \(J_c(z)\) be its prescribed jet in \(z=x-c\).
To obtain it, substitute \(u=z/\delta\) at \(1\) and \(u=-2z/\delta\) at \(-1\)
on the right of \eqref{eq:hermite}, multiply by \(s_0\), and truncate
below degree nine. The correction is
\begin{equation}\label{eq:crt}
 \sum_{c=\pm1}(x+c)^9
 \left.\left[J_c(z)\sum_{j=0}^8
       \frac{(-1)^j\binom{8+j}{j}z^j}{(2c)^{9+j}}\right]_{<9}
 \right|_{z=x-c}.
\end{equation}
Indeed the second factor in the truncation is the inverse of
\((2c+z)^9\) modulo \(z^9\), and the other summand vanishes to order
nine. The base polynomials have zero jets through order eight.

\begin{proof}[Proof of Proposition~\ref{prop:19}]
The top coefficients are \(-511/2\) and \(1\), respectively. The
Sturm sequence starting with \(f',f''\), using negative remainders
until a nonzero constant is reached, has sign variations \(10,8\)
at \(-\infty,+\infty\). At the rational test points
\[
 -1/2,\quad 1/2,\quad 1001/1000,\quad 2
\]
the signs of \(f'\) are \(-,+,+,-\), respectively. These checks
use \eqref{eq:crt} over \(\Q\). Positive rescaling after each division
does not change the variations. The two real critical points therefore
give a minimum followed by a maximum. The left arc extends up to
infinite height.

Apply the calculation \eqref{eq:horner} with
\(A_\pm(u)=f(X_\pm(u))/s_0\) and \(B_\pm(u)=g(X_\pm(u))/s_0\)
using the full polynomials. Both \(A_\pm\) are increasing on
\([-4,4]\) by the critical point brackets and \(4\delta<1/1000\).
Substitution gives \(A_\pm(-4)<w(h)<A_\pm(4)\) at all the samples.
Thus the heights \(s_0 w(h)\) use the same two inner arcs.
The inequalities \eqref{eq:bounds} hold now with \(L_{19}\) from
Table~\ref{tab:bounds}, including separate checks of the negative
samples. This proves \(35\) changes of sign for the actual pair.

Two further rational checks establish regularity of the whole interval
and simplicity without perturbing the example. Form
\begin{align*}
 D_f(t)&=\Res_x(f(x)-t,f'(x)),\\
 R_{f,g}(x)&=\Res_y\left(\frac{f(y)-f(x)}{y-x},
                             \frac{g(y)-g(x)}{y-x}\right).
\end{align*}
Their respective degree bounds are \(18\) and \(306=18\cdot17\).
For the first, use the product over the roots of \(f'\). For the second,
the two divided differences have total degrees \(a=18,b=17\)
and constant leading coefficients in \(y\). In the Sylvester matrix
with descending powers, a coefficient in zero-based column \(j\) of
a row shifted by \(i\) has \(x\)-degree at most \(j-i\). Summing over
a determinant term gives at most
\(\binom{a+b}{2}-\binom a2-\binom b2=ab\).

All denominators in the construction are invertible modulo \(1009\).
The following data are over \(\mathbb F_{1009}\), with monic gcd.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
\(R\)&degree&leading coefficient&\(R(0)\)&\(\gcd(R,R')\)\\
\midrule
\(D_f\)&18&137&594&1\\
\(R_{f,g}\)&306&918&727&1\\
\bottomrule
\end{tabular}
\end{center}
To reproduce each row with degree bound \(q\), evaluate the Sylvester
determinant at \(0,\ldots,q\) in the displayed variable. With \(r_i\)
these values and \(\nabla r_i=r_{i+1}-r_i\), reconstruct
\(\sum_{j=0}^q(\nabla^j r_0)\binom{X}{j}\) and use Euclidean division
against its derivative. This interpolation is valid since \(q<1009\).
Full degree and coprimality imply squarefreeness in characteristic zero
by reduction of the discriminant.

It follows from \(D_f\) that \(f\) is Morse, so conjugation rules out
any further real critical values. For a zero on the chosen pair, write
\(x,y\) for the two distinct inverse images. The first divided difference
has \(y\)-derivative \(f'(y)/(y-x)\ne0\) there. It therefore has a
local analytic linear factor in the second variable with root \(y(x)\).
By multiplicativity of the resultant, \(R_{f,g}\) has the local factor
\((g(y(x))-g(x))/(y(x)-x)\), up to a unit, with the remaining factor
analytic. Since \(f'(x)\ne0\), \(x\) is a local parameter for height.
A multiple zero of the integral would force a multiple zero of
\(R_{f,g}\), which the second row excludes.
\end{proof}

\section{The exact quartic counts}\label{sec:quartic}

Gavrilov and Movasati \cite[p.~243]{GM} suggested that their upper
bound three might be unattainable over \(\R\) for \((m,n)=(4,3)\).
Their Proposition~6 concerns the symmetric polynomial \(x^4-x^2\).
The following asymmetric example distinguishes two versions of the
real problem.

\begin{theorem}\label{thm:quartic}
One has \(\zp(4,3)=3\) and \(\za(4,3)=2\). Both counts can be achieved
with simple zeros. In the notation of \cite{GM}, \(Z(4,3,\R,0)=3\).
\end{theorem}

\begin{proof}
Translate the argument and apply an affine change of height to write
\(f=x^4+px^2+qx\). Set \(g=c_3x^3+c_2x^2+c_1x+c_0\).
For two distinct real points in one fiber write \(x_\pm=u\pm v\),
\(v>0\). Equality of their \(f\)-values gives
\[
 4u(u^2+v^2)+2pu+q=0.
\]
If \(q\ne0\) then \(u\ne0\), and
\begin{equation}\label{eq:quartic}
 \begin{aligned}
 v^2&=-u^2-p/2-q/(4u),\\
 u\,\frac{g(u+v)-g(u-v)}{2v}
 &=2c_3u^3+2c_2u^2+(c_1-pc_3/2)u-qc_3/4.
 \end{aligned}
\end{equation}
Each \(u\) determines at most one pair and hence one height. This
gives at most three isolated zeros. When \(q=0\), either \(u=0\)
identically on the fixed pair or \(u^2+v^2=-p/2\) identically, by
analyticity. In the first case the difference quotient is
\(c_3v^2+c_1\), and in the second it is
\(c_3(2u^2-p/2)+2c_2u+c_1\). Each parameter \(v^2\) in the first
case or \(u\) in the second determines the height, giving at most
one or two isolated zeros, respectively.

To attain three zeros take
\[
 f=x^4-8x^2+8x,\qquad g=20x^3-61x^2+42x.
\]
The cubic in \eqref{eq:quartic} is
\(40(u-4/5)(u-1)(u-5/4)\). The heights, computed as the mean of the
two equal \(f\)-values, are
\[
\begin{array}{c|ccc}
 u&4/5&1&5/4\\ \hline
 v^2&43/50&1&67/80\\
 t&-2871/2500&0&2871/1600
\end{array}
\]
Sign changes place the three roots of \(f'/4=x^3-4x+2\) in
\((-3,-2)\), \((1/2,1)\), and \((3/2,17/10)\). The minima are at most
\(f(-2)=-32\) and \(f(5/3)=-95/81\), respectively, and the maximum
is at least \(f(1/2)=33/16\). All three heights are between the
higher minimum and the maximum, where the four real roots are ordered
\(x_1<x_2<x_3<x_4\). In each column, squaring gives
\[
 -2<u-v<1/2,\qquad u+v>17/10.
\]
Thus the pair is always \(x_2,x_4\). Both branches are increasing
with positive derivative, so \(u'(t)>0\) and all three zeros are
simple. The complex neighborhood argument of Section~\ref{sec:intro}
and the upper bound of \cite[Theorem~1]{GM} give \(Z(4,3,\R,0)=3\).

Now suppose the two roots are adjacent. Only \(qc_3\ne0\) could
yield three isolated zeros. In this case \(u\) has constant nonzero
sign on \(J\). If three distinct roots of the cubic are attained,
their product is \(q/8\). Their real geometric mean lies between them,
so the branch passes through \(8u^3=q\). But
\[
 f'(u\pm v)=8uv^2\pm v(8u^2-q/u).
\]
At that point the two derivatives have the same nonzero sign,
impossible at consecutive simple roots of a real polynomial minus
a regular value.

Finally keep the displayed quartic and take
\(g=x^3+(317/90)x^2+(49/45)x\).
The cubic has roots \(-2,-9/5,5/18\). The first two give
\(v^2=1,421/225\) and \(t=-15,-248864/50625\), respectively.
The right minimum is greater than \(-4\), since there \(x>3/2\)
and \(f=(x^2-4)^2+8x-16\). Both heights lie strictly between the
two minima, where just the two left roots are real. They are adjacent.
The common height is a rational function of \(u\ne0\) by
\eqref{eq:quartic} and averaging the two \(f\)-values. Composing it
with the analytic \(u(t)\) gives \(t\), so \(u'(t)\ne0\). Both
zeros are simple.
\end{proof}

\paragraph{Computation.}
The integer and rational checks in Sections~\ref{sec:nine}--\ref{sec:quartic}
can be reproduced with the accompanying \texttt{verify.py}, which
also compares \eqref{eq:crt} with the expanded coefficients in
\texttt{pair19.json}. The finite third-order calculation in
Remark~\ref{rem:finite} is provided in \texttt{moments.py}.
All use only the Python standard library. The arguments for arbitrary
degrees and for the two successive small-parameter choices are analytic.

\paragraph{Use of AI.}
OpenAI Codex assisted with mathematical development, preparation of
the manuscript, and computational checks. The general results rely
on the proofs in the text.


\begin{thebibliography}{9}
\raggedright
\bibitem{BMNP}
J.~L. Bravo, P.~Marde\v{s}i\'c, D.~Novikov and J.~Pontigo-Herrera,
\emph{Infinitesimal and tangential 16-th Hilbert problem on zero-cycles},
Bull. Sci. Math. \textbf{202} (2025), 103634.
\href{https://doi.org/10.1016/j.bulsci.2025.103634}{doi:10.1016/j.bulsci.2025.103634}.
Preprint \href{https://arxiv.org/abs/2312.03081v1}{arXiv:2312.03081v1} (2023).

\bibitem{GM}
L.~Gavrilov and H.~Movasati,
\emph{The infinitesimal 16th Hilbert problem in dimension zero},
Bull. Sci. Math. \textbf{131} (2007), 242--257.
\href{https://doi.org/10.1016/j.bulsci.2006.04.003}{doi:10.1016/j.bulsci.2006.04.003}.

\bibitem{MU}
M.~Uribe and H.~Movasati,
\emph{Limit Cycles, Abelian Integral and Hilbert's Sixteenth Problem},
31st Brazilian Mathematics Colloquium, IMPA, Rio de Janeiro, 2017.
\href{https://w3.impa.br/~hossein/myarticles/Movasati-Uribe-2017.pdf}{\mbox{ISBN 978-85-244-0437-5}}.
\end{thebibliography}
\end{document}